\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=24mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathpazo}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counting short Goldbach-type decompositions with one permitted small prime factor},pdfauthor={Rui Hao},
 pdfsubject={Number theory},pdfkeywords={Goldbach decompositions, Chen primes, sieve methods, twin primes}}
\definecolor{ink}{HTML}{173C4B}
\definecolor{accent}{HTML}{22615F}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}{-2.4ex plus -.5ex minus -.2ex}{1.2ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{-1.9ex plus -.3ex minus -.2ex}{.65ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt}{4pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem*{thm}{Theorem}
\newtheorem*{corollary}{Corollary}
\newtheorem*{lem}{Lemma}

\newcommand{\topic}[1]{\par\smallskip\textbf{#1.}\enspace}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\BB}{\mathcal B}
\newcommand{\SSer}{\mathcal S}
\newcommand{\ee}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\ind}{\mathbf 1}

\newcommand{\asympA}{\asymp_{A_0}}

\newcommand{\coeffs}{1\le a_i,b_i\le(\log x)^C}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/pdf/#1}{arXiv:#1}}
\newcommand{\code}[1]{{\small\fontencoding{OT1}\fontfamily{cmtt}\selectfont #1}}
\begin{document}
\thispagestyle{plain}
{\color{accent}\small\textsc{Analytic number theory}\hfill December 28, 2026\par}
\vspace{6pt}
{\color{ink}\LARGE\bfseries Counting short Goldbach-type decompositions\\[2pt]with one permitted small prime factor\par}
\vspace{4pt}
{\large Rui Hao\par}
\vspace{4pt}
{\color{accent}\hrule height .65pt}
\vspace{5pt}
\begingroup\small
\textbf{Abstract.} Let \(M_D=\lcm(1,\ldots,D)\), \(m=1+M_D(t+1)\) and
\(D^2/2<h<D^2\). Require \(h-1\) prime. Set \(r=1\) if \(h+1\)
is prime, and also allow \(h+1=rs\) for primes
\((h-1)^{1/10}\le r\le D<s\). We count ordered pairs \((t,h)\)
for which \(m\) is composite, \(m-h\) is prime and \((m+h)/r\)
has at most two prime factors counted with multiplicity, each at least
\(K^{1/10}\). For \(K\le t<2K\) and sufficiently large
\(D\le A_0\log\log K\), with \(A_0>0\) fixed, the count has order
\(KD^2/(\log K)^2\). Existence in the \(r=1\) part for arbitrarily
large \(D\) is equivalent to the twin prime conjecture and remains open.\par
\par
\endgroup

\section{A count with a specified divisor}
Write \(2m=(m-h)+(m+h)\). If \(m\equiv1\pmod{M_D}\), a small
prime dividing \(m+h\) divides \(h+1\) as well. We allow one such
prime, specify it via the factorization of \(h+1\), and count the
resulting decompositions. The issue is how much the total count
can say about the decompositions having no small factor.

All parameters \(D,K,t,h\) are integers. Fix \(A_0>0\) and write
\[
 \begin{gathered}
 8\le D\le A_0\log\log K,\quad M=M_D=\lcm(1,\ldots,D),\quad
 L=\frac{\log D}{\log K},\\
 K\le t<2K,\qquad m=1+M(t+1),\qquad Z=K^{1/10}.
 \end{gathered}                                                \tag{1}
\]
All logarithms are natural. Let \(\PP\) be the primes and \(P_2\)
the integers greater than one with at most two prime factors counted
with multiplicity. Write \(P^-(v)\) for the least prime factor of
\(v>1\). We call \(v\) \(Z\)-rough if \(P^-(v)\ge Z\).

Let \(\HH_D\) be the set of offsets \(D^2/2<h<D^2\) with \(h-1\)
prime satisfying one of the two conditions
\[
 \begin{array}{ll}
 r=1, & h+1\in\PP,\\
 r>1, & h+1=rs,\quad r,s\in\PP,\quad (h-1)^{1/10}\le r\le D<s .
 \end{array}                                                    \tag{2}
\]
These conditions determine \(r=r(h)\) uniquely. For \(h\in\HH_D\)
write \(C_D(h;K)\) for the number of \(t\)'s in (1) for which
\[
 m\ \text{is composite},\qquad m-h\in\PP,\qquad
 \frac{m+h}{r}\in P_2,\qquad P^-\!\left(\frac{m+h}{r}\right)\ge Z .
                                                                 \tag{3}
\]
The quotient is integral since \(r\mid M\) and \(r\mid h+1\).

\begin{thm}
For all sufficiently large \(D\) and \(K\ge K_0(A_0)\) in (1),
\[
 |\HH_D|\asymp\frac{D^2}{(\log D)^2},\qquad
 N=\sum_{h\in\HH_D}C_D(h;K)\asympA\frac{KD^2}{(\log K)^2}.       \tag{4}
\]
Here \(N\) counts ordered pairs \((t,h)\), and the constants in
its two-sided bound depend at most on \(A_0\).
\end{thm}

\clearpage
\section{The offsets in the upper half}
The factor conditions in (2) allow a weighted count of Chen primes.
They also determine the permitted small divisor of \(m+h\)
from \(h\) alone. In fact, for \(p\le D\) we have
\[
 p\mid m-h\ \Longleftrightarrow\ p\mid h-1,\qquad
 p\mid m+h\ \Longleftrightarrow\ p\mid h+1 .
\]
The right-hand equivalence follows from \(p\mid m-1\), as does the
left-hand one. For an offset in (2), this determines the possible
small prime divisors of each summand. The multiplicity of \(r>1\)
in the right summand still has to be controlled.

\topic{A weighted lower bound}
Let \(\mathcal E_D\) consist of the offsets \(D^2/2<h<D^2\) such that
\(n=h-1\) is prime, \(n+2\in P_2\), and all prime divisors of
\(n(n+2)\) are at least \(n^{1/10}\).
Apply Bienvenu, Shao and Ter\"av\"ainen~\cite[Theorem~1.1]{BST}
to their weight \(\theta_1\) with parameters
\[
 X=D^2,\qquad d=t=L=1,\qquad \eta=\tfrac14,\qquad
 \psi(h)=h-1,\qquad I=[\lfloor X/2\rfloor+1,X-1].
\]
Here \(X\) is the size parameter called \(N\) in that theorem, and
\(t,L\) in this display are local to it. A single form has finite
complexity. The convex interval \(I\) has length at least \(X/4\)
for large \(X\), and \(\psi(I)\subset[1,X]\).
At every prime \(p\), choosing \(h\equiv0\pmod p\) gives
\(\psi(h)(\psi(h)+2)\equiv-1\pmod p\), so the local constant is
positive. Consequently
\[
 \sum_{h\in I\cap\mathbb Z}\theta_1(h-1)
    =\sum_{h\in\mathcal E_D}(\log(h-1))^2\gg D^2.
\]
This gives \(|\mathcal E_D|\gg D^2/(\log D)^2\).

\topic{The upper bound and the sieve cutoff}
We use the upper-bound sieve of Tao and Ter\"av\"ainen~\cite[Lemma~3.2]{TT}.
The number of integers in a translated interval of length \(Y\)
avoiding a bounded number \(\omega(p)\) of classes at each \(p\le Y\)
is \(\ll Y\prod_{p\le Y}(1-\omega(p)/p)\). Unused primes have
\(\omega(p)=0\).
For \(\mathcal E_D\), sieve \(h\) only for \(p\le D^{1/10}\).
Since \(h-1>D\), both \(h-1\) and \(h+1\) avoid such primes.
The forbidden classes \(1,-1\) coincide at \(2\) and are distinct at
every odd prime. Mertens' product theorem now gives
\(|\mathcal E_D|\ll D^2/(\log D)^2\).
Sieving to \(D\) would remove the very factor permitted in (2).

\topic{Two small factors}
If \(h+1=rs\) with both primes at most \(D\), both exceed \(D/2\).
For each fixed such prime \(r\), the primes \(s\) and \(rs-2=h-1\)
are too large to equal any \(2<p<D^{1/10}\). Thus \(s\) avoids
\(0,2r^{-1}\pmod p\) for these primes. The same upper sieve gives
\(O(D/(\log D)^2)\) choices of \(s\) for each \(r\). The
\(O(D/\log D)\) possible \(r\)'s account for at most
\(O(D^2/(\log D)^3)\) offsets, including squares.

Finally, both prime factors cannot exceed \(D\) since \(h+1\le D^2\).
After removing the two-small-factor case we obtain exactly \(\HH_D\).
This proves the first estimate of (4).

\clearpage
\section{The local factors and the sum over centers}
For two linear forms \(L_i(n)=a_i n+b_i\), let \(\nu(p)\) be the
number of roots of \(L_1L_2\bmod p\). We use the following common
input, the constant-weight case of Matom\"aki and
Shao~\cite[Theorem~6.4]{MS}. Section~\ref{sec:input} verifies the
applicability of that result here.

\begin{lem}[Two forms]
Suppose \(\coeffs\), \(a_1b_2-a_2b_1\ne0\) and \(\nu(p)<p\) for all
primes. For fixed \(C\) and sufficiently large \(x\), the number
of \(x\le n<2x\) with \(L_1(n)\) prime and \(L_2(n)\) an
\(x^{1/10}\)-rough member of \(P_2\) is
\[
 \gg_C\frac{x}{(\log x)^2}\SSer,\qquad
 \SSer=\prod_p\frac{1-\nu(p)/p}{(1-1/p)^2}.
\]
\end{lem}

Take \(x=K\) and fix \(h\in\HH_D\). Use
\[
 L_1(t)=Mt+M+1-h,\qquad
 L_2(t)=\frac Mr t+\frac Mr+\frac{h+1}r,\qquad
 a_1b_2-a_2b_1=\frac{2Mh}{r}.
\]
By Chebyshev's estimate, \(\log M=O(D)\). Also \(M\ge2^{D-1}>D^2\).
Indeed \(D\binom{D-1}{j}\mid M\) for \(0\le j<D\), since each prime
power \(q\le D\) contributes at most one in
\(\lfloor D/q\rfloor-\lfloor j/q\rfloor-\lfloor(D-1-j)/q\rfloor\).
Average over \(j\). Thus the coefficients are positive integers
bounded by \((\log K)^{C(A_0)}\).

For \(p\le D,\ p\ne r\) there are no roots, by (2) and the fact
that \(r\) is invertible at these primes. For
\(p=r>1\), the prime \(r\) is odd and \(L_1\equiv2\pmod r\).
If \(r^2\le D\), then \(L_2\equiv s\not\equiv0\pmod r\).
If \(r^2>D\), then \(r\nmid M/r\), giving exactly one root.
At \(p>D\) the two roots coincide just when \(p\mid h\).
At most one such prime divides \(h\). Thus the forms are admissible.
With \(\eta=1-1/r\) when \(r>1,\ r^2>D\), and \(1\) otherwise,
\[
 \SSer=\eta\prod_{p\le D}(1-1/p)^{-2}
 \prod_{p>D}\left(1-\frac1{(p-1)^2}\right)
 \prod_{\substack{p>D\\p\mid h}}\frac{p-1}{p-2}
 \asymp(\log D)^2 .
\]
Indeed the first product has order \((\log D)^2\) by Mertens'
theorem. The second stays bounded away from zero and the last has
at most one factor. Since \(\eta\ge2/3\), the lemma yields
\(\gg_{A_0}KL^2\) choices of \(t\) before restricting \(m\).

For \(D<p<Z\) the forbidden classes of \(m\) are \(h,-h\), and
also \(0\) when counting prime centers. Since \(p\nmid Mr\), these
translate to the same number of classes of \(t\). At \(p\mid h\)
they coalesce, at cost at most \((p-1)/(p-3)\le5/4\).
The upper sieve gives \(O(KL^2)\) choices in total and \(O(KL^3)\)
with \(m\) prime. Subtraction is valid since \(L=o(1)\) uniformly.
Therefore
\[
 C_D(h;K)\asympA KL^2\quad(h\in\HH_D).                         \tag{5}
\]
Summing (5) gives \(N\asympA |\HH_D|KL^2\), proving (4).

\clearpage
\section{The contribution with no small factor}
Let \(N_1\) and \(N_{>1}\) denote the contributions from \(r=1\)
and \(r>1\) respectively. Write
\[
 U_D=\#\{D^2/2<h<D^2:h-1,h+1\in\PP\}.
\]

\begin{corollary}
There are positive constants \(c_{A_0},C_{A_0}\) such that, in the
range of the theorem,
\[
 N=N_1+N_{>1},\qquad
 c_{A_0}U_DKL^2\le N_1\le C_{A_0}U_DKL^2 .                   \tag{6}
\]
Existence of \(N_1>0\) for arbitrarily large \(D\) and some \(K\)
in (1) is equivalent to the twin prime conjecture.
\end{corollary}

\begin{proof}
The \(r=1\) class has exactly \(U_D\) offsets. Summing (5) gives (6)
even for \(U_D=0\). If the first class occurs for unbounded \(D\),
then \(h-1>D\) gives unbounded lower twin primes. Conversely, from
arbitrarily large twin midpoints \(h\) choose
\(D=\lfloor\sqrt h\rfloor+1\). For large \(h\),
\(h<D^2\le h+2\sqrt h+1<2h\). Each resulting \(D\) has \(U_D>0\).
Choose \(K\) sufficiently large for that \(D\) and apply (6).
\end{proof}

When \(r>1\), \(m+h\) contains exactly one prime at most \(D\),
with multiplicity one, since the quotient is \(Z\)-rough and \(Z>D\).
The center congruence alone would not ensure this multiplicity when
\(r^2>D\). The same prime divides \(h+1=rs\), making it composite.
The total lower bound in (4) allows the entire count at a given
\(D\) to come from \(N_{>1}\).

\subsection{One center with both kinds of offset}
At \(D=12\) we have \(M=27720\). Choose the composite center
\[
 m=166321=1+6M=59\cdot2819 .
\]
Both offsets below lie in \(72<h<144\). Single numbers in the last
four columns are prime.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}rrcrrl@{}}
\toprule
\(h\)&\(r\)&\(h-1\)&\(h+1\)&\(m-h\)&\(m+h\)\\
\midrule
84&5&83&\(85=5\cdot17\)&166237&\(166405=5\cdot23\cdot1447\)\\
102&1&101&103&166219&\(166423=163\cdot1021\)\\
\bottomrule
\end{tabular}
\end{center}
At \(h=84\), \(5^{10}\ge83\), \(5\le12<17\) and
\((m+h)/5=33281=23\cdot1447\). Both factors of the quotient exceed
\(12\), yet \(h+1\) is composite. This rules out a pointwise
implication from the permitted small factor to twins at the same
offset. At \(h=102\), the inner primes are \(101,103\), and the right
summand has no small divisor. Thus both cases occur at this center. These finite checks at \(t=5\)
concern only the factor structure.

\topic{Scope}
The count concerns the specific family (2). Permitting one arbitrary
small factor on the right need not impose these inner conditions.
A center contributes once per qualifying offset. Equation (4) gives
neither the order of the number of distinct centers nor an exact
leading constant. Its range requires \(K\ge\exp(\exp(D/A_0))\)
and supplies no corresponding lower bound at \(K\le\exp(O(D))\).

\clearpage
\section{Justification of the two-form input}\label{sec:input}
The one-sided problem in \cite{HB} uses the same two-form estimate
and upper-bound sieve. In the present application \(r\) need not
equal one, so the second form may have leading coefficient \(M/r\).
The proof below allows different leading coefficients. We give the constant-weight verification needed for
\cite[Hypothesis~6.3 and Theorem~6.4]{MS} here. The full derivation
of the linear-sieve bounds, including the sign of the constant, is
also given in \cite[Appendix~A]{HB}.

\topic{Ordinary prime distribution}
Use \(\omega_n=1\), \(L_i(n)=a_i n+b_i\), \(\Delta=a_1b_2-a_2b_1\),
\(z=x^{1/10}\), \(w=x^{1/3-\ee}\), \(R=x^{1/2-\ee}\), for a sufficiently
small fixed \(0<\ee<1/30\). All sums in \(n\) are on \([x,2x)\).
Each form is primitive by admissibility.
For \((d,a_2\Delta)=1\), \(d\mid L_2(n)\) selects one reduced
class of \(L_1(n)\bmod a_1d\), by \(a_2L_1-a_1L_2=-\Delta\).
The main term for the number with \(L_1(n)\) prime is
\[
 \frac{a_1}{\ph(a_1d)}\sum_n\frac1{\log L_1(n)} .
\]
The sum of absolute errors over \(d\le2R\) is
\(O_{H,C,\ee}(x/(\log x)^H)\) for each fixed \(H\) by
Bombieri--Vinogradov and partial summation~\cite[Theorem~17.1]{Ked}.
Indeed \(2a_1R\) has a power saving relative to \((a_1x)^{1/2}\),
and replacing integrals by sums costs \(O(a_1\log x)\) in total.
The well-factorable weights have absolute value at most one.
For the other weights of Hypothesis~6.3, convolution with the
primes in \([P,P')\), \(z\le P\le w,\ P'\le2P\), at level
\(R/P\) produces moduli \(d\le2R\). Each such \(d\) has boundedly
many prime divisors at least \(z\), so the weights stay bounded.

\topic{Prime triple products}
Set \(Y=L_2(2x)\). Let \(\BB_j\) be the sets in
\cite[(6.2)]{MS} restricted to \([L_2(x),Y)\). They consist of
\(p_1p_2p_3\) with \(p_3\ge z,\ p_1p_2^2\le Y\) and either
\(z\le p_1<w\le p_2\) for \(j=1\), or \(w\le p_1\le p_2\) for \(j=2\).
Let \(E_j(q)\) be the largest absolute discrepancy among reduced
classes from \(|\BB_j|/\ph(q)\). With \(Q=x^{1/2-\ee/2}\) we have
\[
 \sum_{q\le Q}E_j(q)\ll_{H,C,\ee} x/(\log x)^H .              \tag{7}
\]

Here are details. Expand by Dirichlet characters. Principal characters
cost \(O(Yz^{-1}(\log x)^2)\), since a product excluded by coprimality
shares with \(q\) a prime at least \(z\), and
\(\sum_{q\le Q}1/\ph(q)\ll\log x\).
For induced characters write \(q=\ell f\) with primitive conductor
\(f>1\) and use
\(1/\ph(q)\le1/(\ph(\ell)\ph(f))\), retaining coprimality with
\(\ell\). Sort each triple once and test the union of the at most
six possible permutations. For \(f\le(\log x)^B\), dropping the
coprimality condition costs the principal-character bound times
\(O((\log x)^B)\). Fixing two primes leaves a bounded union of
intervals for the third, all above \(z\). Siegel--Walfisz
\cite[Theorem~10.11]{Ked} gives any fixed logarithmic saving on the
scale \(Y/(p_1p_2)\), enough after summing the two prime reciprocals
and the small conductors.

\clearpage
For \(F\le f<2F\) above this cutoff, split all primes dyadically.
The tests on the sorted primes are a fixed Boolean combination of
monomial inequalities. After rounding thresholds to integers, unequal
logarithms of the monomials have separation at least \(x^{-B_1}\)
for some fixed \(B_1\), since the integers are polynomially bounded.
Round logarithms on mesh \(x^{-B_1-2}\), shifting each boundary by
half the separation to account for equality. An interval Fourier
expansion on a cyclic group of polynomial size avoiding wraparound
separates each comparison with coefficient norm \(O(\log x)\)
by the geometric sum bound. The fixed combination costs a fixed
power of \(\log x\).

Separate one prime from the other two. The coefficients have
absolute value at most one and two respectively, with coprimality
imposed separately. On boxes meeting the constraints the lengths
satisfy \(UV\ll Y,\ \max(U,V)\ll Y/z\).
By Cauchy--Schwarz and the multiplicative large sieve
\cite[Theorem~16.2]{Ked}, for each \(\ell\) the weighted primitive
character sum per separated block is bounded by a constant times
\[
 \frac{\sqrt{UV(U+F^2)(V+F^2)}}{F}
 \ll \frac{Y}{F}+\sqrt{YU}+\sqrt{YV}+F\sqrt Y .
\]
Here \(1/\ph(f)\le F^{-1} f/\ph(f)\). The last three terms save a
power since \(F\le Q\). Taking \(B\) large absorbs the logarithmic
losses from boxes, Fourier coefficients and \(\sum 1/\ph(\ell)\)
in the first term. This proves (7).

For \((d,a_1\Delta)=1\), \(d\mid L_1(n)\) selects a reduced class of
\(L_2(n)\) modulo \(a_2d\). Put \(X_j=\#\{n:L_2(n)\in\BB_j\}\).
The absolute error from \(X_j\ph(a_2)/\ph(a_2d)\) is at most
\[
 E_j(a_2d)+E_j(a_2)\ph(a_2)/\ph(a_2d).
\]
Summing over \(d\le R\) uses \(a_2R\le Q\), (7), and
\(\sum_{d\le R}\ph(a_2)/\ph(a_2d)\ll\log x\).
Moreover \(X_j=|\BB_j|/\ph(a_2)+O(E_j(a_2))\), with a negligible
relative error by \cite[(6.3)]{MS}, since
\(|\BB_j|\asymp_\ee a_2x/\log x\). This verifies all three parts
of Hypothesis~6.3.

\topic{Two details in the switching argument}
Use set indicators throughout \cite[Appendix~A]{MS}. On
\(z\)-rough \(v=L_2(n)\), the weight
\[
 1-\tfrac12\sum_{\substack{z\le p<w\\p\mid v}}1
   -\tfrac12\ind_{\BB_1}(v)-\ind_{\BB_2}(v)
\]
is nonpositive for \(v\notin P_2\) apart from
\(O(\sum_{z\le p<w}(x/p^2+1))=O(x^{9/10})\) cases of repeated
small factors. Two distinct factors in \([z,w)\) suffice to make the weight
nonpositive. A sorted triple with at most one such factor belongs
to the appropriate set. Four factors with at most one below \(w\)
would give \(v\ge zw^3>Y\).

For a prime block starting at \(P\), use cutoff
\(y=\min(z,\sqrt{R/P})\) in the upper sieve. If
\(s=\log(R/P)/\log z<2\), the sieve product at \(y\) divided by that
at \(z\) is \(2/s+o(1)\) by Mertens' theorem, since the intervening
local factors are \(1-1/(p-1)\). Here \(s\ge5/3\), and
\(F(s)=2e^\gamma/s\) on \([1,3]\) gives \((2/s)F(2)=F(s)\). Thus the same positive
constant applies in the two-form estimate of \cite[Theorem~6.4]{MS}.
The \(O(x^{9/10})\) error is absorbed since
\(\SSer\gg1\) by admissibility and convergence of the generic local
product over \(p>2\).

\clearpage
\section*{Verification and scope}
The file \code{TWThreeSteps.lean} checks the arithmetic structure
after imposing \(Z>D\). Its predicate \code{Marked} uses the threshold
\(>D\) for the quotient's factors. It verifies uniqueness of the
specified divisor, the two examples at \(m=166321\), the failure of
pointwise transfer for \(h=84\) and the implication to infinitely many
twins from unbounded witnesses with \(r=1\). The recorded Lean~4.19.0
run exited with code zero. Across the full development 43 public
theorems were checked without proof placeholders or user-declared
axioms. The counts in (4), the upper-half converse and the analytic inputs
are proved on paper and have not been formalized.
The shared Lean code, Python checks and run logs are in \code{anc/} in the source archive.

\begingroup\small
\section*{Contributions and disclosure}
\topic{Author contribution}
Rui Hao directed the research. His initial idea of using exponentials and logarithms to connect addition of primes with multiplication led him to suggest exploring an algebraic tower. He later proposed focusing on special Goldbach decompositions implying infinitely many twin primes. He asked for the obstruction to be identified through weaker existence problems. This motivated the separation of the two contributions to the count.

\topic{AI assistance and human review}
OpenAI's ChatGPT and Codex assisted in formulating the congruence, factor restrictions and counting problem, developing and checking the proof, reviewing references, performing the calculations, writing verification code and drafting the text. The text was primarily generated by AI. Rui Hao has checked and understood parts of the argument. He has not independently verified every proof. He has authorized public posting of this version on Hexagon.

\topic{Distribution terms}
The \href{https://hexagonmath.org/licenses/nonexclusive-distrib-no-ai-training/1.0/}{HEX NOAI 1.0} license permits perpetual, non-exclusive distribution by Hexagon. It grants no permission to train or fine-tune AI or machine-learning models, including for commercial use.
\endgroup


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{4pt}
\raggedright
\bibitem{BST}
P.-Y.~Bienvenu, X.~Shao and J.~Ter\"av\"ainen,
\emph{A transference principle for systems of linear equations, and
applications to almost twin primes}, \arxiv{2106.09001v2} (2022).
Theorem~1.1, pp.~2--3.
\bibitem{HB}
R.~Hao, \emph{Twin primes and a one-sided almost-prime Goldbach problem},
companion manuscript (2026). Two-form proposition and Appendix~A.
\bibitem{Ked}
K.~S.~Kedlaya, \emph{Notes on analytic number theory}, online edition,
\href{https://kskedlaya.org/ant/chap-errorbounds2.html}{Theorem~10.11}
(Siegel--Walfisz),
\href{https://kskedlaya.org/ant/chap-largesieve2.html}{Theorem~16.2}
(multiplicative large sieve) and
\href{https://kskedlaya.org/ant/chap-bombieri.html}{Theorem~17.1}
(Bombieri--Vinogradov).
\bibitem{MS}
K.~Matom\"aki and X.~Shao, \emph{Vinogradov's three primes theorem
with almost twin primes}, \arxiv{1512.03213v2} (2017).
Hypothesis~6.3 and Theorem~6.4, pp.~15--16, and Appendix~A,
pp.~29--33.
\bibitem{TT}
T.~Tao and J.~Ter\"av\"ainen, \emph{The Hardy--Littlewood--Chowla
conjecture in the presence of a Siegel zero}, \arxiv{2109.06291v2}
(2022). Lemma~3.2, p.~12.
\end{thebibliography}
\endgroup
\end{document}